\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Deciding Statistical Security in Bounded-Round Two-Party Computation},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\law}{\mathcal L}

\newcommand{\N}{\mathbb N}
\title{\bfseries\fontsize{17}{20}\selectfont Deciding Statistical Security in\\ Bounded-Round Two-Party Computation}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
Can one decide whether two parties can evaluate a given randomized
function in $r$ messages with statistical error at most $\eps$?
We give a decision procedure for passive security without setup.
The inputs, outputs and target table are finite, but a single
message may take countably many values. Each party's simulated view
is compared jointly with both outputs, separately on every input pair.

We give an explicit bound on the number of possible messages at
each turn. It depends only on the four alphabet sizes and preserves
both the entire output law and all the simulation errors. The proof
rescales each retained branch of a protocol and the probabilities
assigned to it by both simulators by the same factor. The minimum
error is attained and, for a rational table, is a computable real
algebraic number. The conclusions also hold with a separate exact
correctness requirement whenever that requirement is feasible.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
Guy Zyskind asked which recent mathematical results could help
resolve open questions in secure computation. He directed the
investigation toward theoretical feasibility, asked how the answer
compared with his earlier work on private sampling, and selected
the bounded-round statistical question for a separate paper and
formal verification.

OpenAI's Codex identified the question of Basu and coauthors and
proposed rescaling both simulators together with a real protocol
branch. Codex developed the proof for countable message alphabets,
derived the decision and optimization results, and wrote the paper.
Codex agents formalized the compression, attainment and polynomial
encoding arguments in Lean. A separate Codex agent reviewed the proof.
\clearpage
\pagenumbering{arabic}

\section{Introduction}

Alice and Bob hold private inputs. They wish to sample a prescribed
pair of outputs using independent private randomness. A party who
observes its own computation should learn little beyond its prescribed
output. For a given number of messages, can one decide how small
the simulation error can be?

Basu, Khorasgani, Maji and Nguyen~\cite[Section~1, p.~5]{BKMN23}
ask whether the existence of an $r$-round $\eps$-secure protocol
is decidable. They ask the corresponding question for a given
communication budget in~\cite[Section~2]{BKMN25}. For perfect
security their earlier work~\cite[Theorems~1 and~2]{BKMN22}
decides both problems by a geometric description of reachable
distributions. At positive error one must allow discrepancies
between the real and ideal laws. Their location in the transcript
tree matters, since each simulator has access to only one input
and one output.

We answer these questions for the following statistical formulation.
The error for a corruption is the total variation distance between
the real view together with the two outputs and its ideal counterpart.
We take the maximum over the two passive corruptions and all input
pairs. One message from one party is one round. We allow arbitrary
real probabilities, no setup, and a public transcript tree. Section~\ref{sec:model}
specifies the experiment and Section~\ref{sec:variants} treats
related conventions.

\begin{theorem}\label{thm:decision}
Let $F$ be a rational table of distributions on $A\times B$ indexed
by $X\times Y$, with all four alphabets finite and nonempty. Given
$r\in\N$ and rational $\eps\ge0$, it is decidable whether there exist
a protocol of at most $r$ messages and two simulators with error at
most $\eps$. The minimum error
is attained and is a computable real algebraic number.

The same conclusions hold for a prescribed bit budget, or both
budgets together. One may also require the real output law to
equal $F$ exactly. In this case the procedure detects infeasibility
or returns the minimum subject to that condition.
\end{theorem}

The main obstacle is that bounding the number of messages does
not bound their lengths. Write $u=|X|$, $v=|Y|$, $a=|A|$ and
$b=|B|$. We prove that at each turn it suffices to offer
\begin{equation}\label{eq:H}
 H=\max(u,v)+ua+vb+2uv+uvab
\end{equation}
choices. In particular, at most $\ceil{\log_2 H}$ bits per message
suffice to attain the optimum. This bound is independent of the
accuracy and of the number of messages. When only the two simulation
errors on each input matter, one can omit the term $uvab$.

\pa{Proof idea}
A simulator assigns a probability to each terminal transcript for
each possible local input and ideal output. Suppose that we multiply
the probability of one outgoing message by a constant on every
input of its sender. This multiplies the real probabilities of
all leaves below it by that constant. If we multiply the masses
of both simulators on the same leaves by the same constant, every
absolute difference in the error calculation scales linearly.
We can now keep a small number of branches by preserving finitely
many sums. These sums include the normalizations of every simulator
distribution. Dropping those constraints could give a different
simulator for each value of the other party's input.

\pa{Relation to unbounded interaction}
The quantifier over the communication bound changes the problem.
For exact common-output sampling, deciding whether \emph{some}
finite worst-case bound works is undecidable~\cite{Finite}.
With almost-sure termination, deciding whether the infimum of
the error is zero is also undecidable~\cite{Eventual}.
A separate nine-output example~\cite{Separation} has infimum zero
with exact correctness and no perfectly private terminating protocol.
Our theorem gives a minimum for each specified message bound, including
for that example. It supplies no bound on the number of messages
one should try in an unrestricted search.

\section{The statistical experiment}\label{sec:model}

The table entry $F_{xy}(\alpha,\beta)$ is the probability that
Alice receives $\alpha\in A$ and Bob receives $\beta\in B$ in the
ideal experiment. Common outputs correspond to a table supported on
the diagonal. The protocol has independent private tapes, independent
also of the inputs. A public transcript determines whether the parties
stop and, if they continue, who speaks. Each outgoing alphabet is
finite or countable. At termination each party produces an output
from its input, its tape and the transcript. We allow all measurable
local rules. In particular, an arbitrary finite distribution is a
permitted local choice. A bit budget uses a public binary tree with
no free signals for message lengths.

Write $V_P$ for the full real view of party $P$, including its input,
tape, transcript and local output. Write $A',B'$ for the real outputs
and $\alpha,\beta$ for the ideal outputs. A simulator $S_P$ is a
randomized map from the local input and ideal output to a view.
With $i_A=x$, $i_B=y$, $o_A=\alpha$ and $o_B=\beta$, the comparison is
\[
 \TV\left(\law(V_P,A',B'\mid x,y),
          \law(S_P(i_P,o_P),\alpha,\beta\mid x,y)\right).
\]
Total variation is the supremum of the absolute probability
difference over events. On a countable space it equals half the
$\ell^1$ distance. The same pair of simulators must work on all
inputs. Taking the maximum over $P,x,y$ defines the error of a
protocol with these simulators. In particular it bounds the error in
the output law by projection. Exact correctness is an optional
additional equality of laws.

\subsection{Keeping just the transcript and outputs}

At each public prefix we may specify the distribution of the next
message for each input of the sender. At a terminal transcript $t$
let $U_t(\alpha\mid x)$ and $W_t(\beta\mid y)$ be the two local
output distributions. For fixed inputs the probability of reaching
$t$ is the product $w_{xy}(t)$ of the conditional edge probabilities.
Thus the real projected law is
\begin{equation}\label{eq:real}
 R_{xy}(t,\alpha,\beta)=
 w_{xy}(t)U_t(\alpha\mid x)W_t(\beta\mid y).
\end{equation}
Indeed, consistency with any prefix imposes one event on each
private tape. At positive probability the two conditioned tapes
are independent, and their laws depend only on the respective
inputs and the prefix. Use arbitrary conditional distributions at
null local histories. Conversely the displayed description is
realized by fresh independent local choices at each turn.

For each $(x,\alpha)$ let $s^A_{x\alpha}$ be a distribution on
terminal transcripts. Define $s^B_{y\beta}$ analogously. Put
\begin{align*}
 I^A_{xy}(t,\alpha,\beta)&=F_{xy}(\alpha,\beta)s^A_{x\alpha}(t),\\
 I^B_{xy}(t,\alpha,\beta)&=F_{xy}(\alpha,\beta)s^B_{y\beta}(t).
\end{align*}

\begin{lemma}\label{lem:project}
The achievable upper bounds on the individual full-view errors
are exactly those achievable for
\begin{equation}\label{eq:TV}
 E^P_{xy}=\frac12\sum_{t,\alpha,\beta}
   \left|R_{xy}(t,\alpha,\beta)-I^P_{xy}(t,\alpha,\beta)\right|.
\end{equation}
This holds for a fixed real protocol, including one with reused
private randomness.
\end{lemma}
\begin{proof}
Project the views to the transcript, replacing any invalid transcript
by a fixed valid leaf. Total variation cannot increase under this
map. The two ideal laws have the displayed form.

Conversely, after simulating $t$, sample the corrupted party's
private record conditional on its own input, $t$ and its own
output. For example, the event on Alice's tape is that she is
consistent with $t$ and returns $\alpha$. The other tape is
restricted separately. Consequently the conditional law used for
Alice requires neither $y$ nor $\beta$. Where the local event has
probability zero fix an arbitrary record. Only conditioning on
individual events of positive probability is needed, even for
infinite tapes.

Apply the same randomized extension to each of the two projected
laws. It reconstructs the real full view on the real side and uses
only allowed information on the ideal side. Total variation cannot
increase under extension. Since the projection recovers the original
triple, the distance is unchanged.
\end{proof}

\section{Bounding the message alphabets}

We first give the finite-dimensional fact used at each node.
Nonnegativity lets us treat countable alphabets without an
approximation at the threshold.

\begin{lemma}\label{lem:cone}
Let $(v_j)_{j\in J}$ be a finite or countable family in
$\R_{\ge0}^D$ with finite coordinate sums. There are nonnegative
$c_j$, at most $D$ of them nonzero, such that
$\sum_j v_j=\sum_j c_jv_j$.
\end{lemma}
\begin{proof}
The zero family is immediate. Select a basis from the family for
its linear span. Write the tail after a finite subfamily containing
this basis in basis coordinates. As the finite subfamily increases
to $J$, these coordinates tend to zero by continuity of the
coordinate maps. Choose the subfamily so that all tail coordinates
have absolute value less than one. Add each coordinate to the unit
coefficient of its basis vector. All coefficients remain nonnegative
and we now have a finite representation of the full sum.

If its positive support is linearly dependent, take a dependence
$(d_j)$ on that support with at least one positive entry. Subtract
$\min_{d_j>0}(c_j/d_j)$ times the dependence from the coefficients.
This preserves their sum against the vectors, keeps every coefficient
nonnegative, and removes at least one vector from the support.
Iteration ends at a linearly independent family.
\end{proof}

\begin{theorem}[Simultaneous compression]\label{thm:compression}
For every protocol of at most $r$ messages and every pair of
transcript simulators there is a protocol of at most $r$ messages
with at most $H$ choices per turn, together with transcript simulators,
that preserves all quantities $E^P_{xy}$ in~\eqref{eq:TV} and all
real output probabilities $\sum_t R_{xy}(t,\alpha,\beta)$.
\end{theorem}
\begin{proof}
Fix a nonterminal prefix. Let $J$ be its set of outgoing messages.
Write $p_j(i)$ for the probability of choosing $j$ on local input
$i$ of the speaker. Let $D_j$ be the set of terminal transcripts
extending this prefix by $j$. Use a vector for each $j$ consisting of
the following four groups.
\begin{enumerate}
\item The $\max(u,v)$ slots for local message probabilities contain
$p_j(i)$ for each input of the speaker, padded by zeros.
\item The $ua+vb$ simulator masses are
$\sum_{t\in D_j}s^A_{x\alpha}(t)$ and
$\sum_{t\in D_j}s^B_{y\beta}(t)$ for every indicated local pair.
\item For each party and input pair include the corresponding
part of the error,
\[
 \frac12\sum_{t\in D_j}\sum_{\alpha,\beta}
 |R_{xy}(t,\alpha,\beta)-I^P_{xy}(t,\alpha,\beta)|.
\]
There are $2uv$ entries.
\item For every input pair and output pair include
$\sum_{t\in D_j}R_{xy}(t,\alpha,\beta)$, giving $uvab$ entries.
\end{enumerate}
Except in the first group the probabilities are measured from
the root. All sums are finite in value. Indeed the sets $D_j$
are disjoint, and each group sums over $j$ to entries bounded by one.

Take coefficients $c_j$ from Lemma~\ref{lem:cone}. Replace
$p_j(i)$ by $c_jp_j(i)$ on every local input. For each $t\in D_j$
multiply every simulator entry at $t$ by $c_j$. Leave subsequent
local rules unchanged. The first group ensures a distribution on
outgoing messages at each local input. The second preserves the
total mass of every simulator on the affected subtree. Since entries
are nonnegative and the global totals remain one, they still define
distributions.

For $t\in D_j$ the real mass in~\eqref{eq:real} and both ideal
masses are now multiplied by $c_j$. The contribution to the error
therefore scales by exactly $c_j$. The third and fourth groups
preserve the requested sums. A branch with $c_j=0$ may be deleted.
A branch with zero real probability but positive simulator mass may
remain in the public tree. No division by its real probability occurs.

Apply the construction at the root and then successively at the
surviving nodes, using the updated probabilities each time.
At each depth only finitely many nodes remain. After at most $r$
levels all alphabets have the stated bound. Omitting the fourth
group proves the smaller bound when preservation of the real output
table is unnecessary.
\end{proof}

The use of a common multiplier across all inputs is essential.
For instance, a simulator for Alice can condition on $x,\alpha$.
A rescaling chosen separately for different values of $y$ would
generally fail to define one distribution for that simulator.

\section{Decision and optimization}

\begin{proof}[Proof of Theorem~\ref{thm:decision}]
By Lemma~\ref{lem:project} and Theorem~\ref{thm:compression}
it suffices to use public trees of depth at most $r$ and branching
at most $H$. There are finitely many shapes with the choices of
speaker included. For a bit budget $c$ we can instead enumerate
the binary trees of depth at most $c$ directly. When both bounds
apply, count maximal consecutive runs by a speaker on each path
of the binary tree and keep just the allowed shapes. This convention
corresponds to prefix-free messages with public endings. Consecutive
messages by the same party can be concatenated.

For a fixed shape use real variables for the local edge probabilities,
the two local output laws at the leaves, and the simulator tables.
Every distribution satisfies linear simplex constraints. All terms
in~\eqref{eq:real} are monomials in these variables. Each absolute
value $|D|$ in~\eqref{eq:TV} may be replaced by a variable $s$ with
$s\ge D$ and $s\ge-D$ when imposing an upper bound on the sum.
Require each error to be at most $\eps$. Under exact correctness
also impose
\[
 \sum_t R_{xy}(t,\alpha,\beta)=F_{xy}(\alpha,\beta)
 \qquad\text{for every }x,y,\alpha,\beta.
\]
These are finite systems of polynomial constraints over the rationals.
Real quantifier elimination~\cite{BPR} decides the resulting disjunction.

The original probability variables range over a compact product
of simplexes. The optional correctness equalities define a closed
subset. The maximum of the errors in~\eqref{eq:TV} is continuous.
Thus if there is any feasible shape, a minimum is attained on one
of the finitely many shapes. Without separate correctness constraints
a zero-message protocol always gives a feasible shape at error one.

Leaving the error bound free in the elimination gives a description
of the attainable upper bounds in $[0,1]$ by univariate polynomial
sign conditions with rational coefficients. Isolate the real roots
of the nonzero polynomials and include the two endpoints. Truth is
constant between consecutive candidates. Since the minimum exists,
it is one of these algebraic numbers and can be identified exactly.
\end{proof}

\begin{corollary}\label{cor:bounded}
For each fixed message bound the decision problem belongs to
$\exists\R$, the class of problems polynomial-time reducible to the
existential theory of the reals. The same holds for a bit budget
$O(\log N)$, where $N$ is the length of the explicit table encoding.
\end{corollary}
\begin{proof}
Use one complete $H$-ary tree of the prescribed depth, or one complete
binary tree of the prescribed bit depth. It has polynomial size
in the stated regimes. Unused branches have probability zero.
Earlier stops can be extended by deterministic messages, and
simulators append the same padding to their transcripts. The
speaker at each node is chosen by a variable satisfying
$s(1-s)=0$. Select between normalized local transition arrays for
the two parties by the coefficients $s$ and $1-s$. Variables for
prefix probabilities, related by the edge equations, keep the
number and encoding length of constraints polynomial. These choices
describe actual protocols, and include a padded representation of
every feasible compressed tree.
\end{proof}

A consequence of the counting-hierarchy theorem in the recent
preprint~\cite{OAI} is that the problems of
Corollary~\ref{cor:bounded} lie in the counting hierarchy.
The two-quantifier version applies to another natural question.
Let a quantifier-free formula over the reals specify a family
of tables on explicitly given alphabets. Does every table in
the family admit its own protocol meeting the same bound?
A counterexample asserts the existence of a valid table in the
family for which every assignment of the protocol and simulator
variables fails the constraints. The resulting existential--universal
sentence has polynomial size in the regimes of the corollary.
The claim follows from~\cite{OAI} and closure under complement.
Only these complexity consequences use that preprint.

\subsection{A minimum that is irrational}

Suppose there are no inputs, the parties want a common fair bit,
and no communication is allowed. We use the joint error without
a separate correctness constraint. The real outputs are independent,
with probabilities $p,q$ of one. The empty transcript has a unique
distribution. By Lemma~\ref{lem:project}, the best achievable error
for these marginals is
\[
 1-\min\{pq,1/2\}-\min\{(1-p)(1-q),1/2\}.
\]
Let $s,t$ be the square roots of the two clipped terms. Then
$s,t\le 1/\sqrt2$ and $s+t\le1$ by Cauchy--Schwarz.
To maximize $s^2+t^2$ over this region one can first increase
the coordinates to reach $s+t=1$. On that segment the maximum
of the convex function occurs at an endpoint. It equals
$1/2+(1-1/\sqrt2)^2$. Choosing $p=q=1/\sqrt2$ realizes this
value. The minimum error is therefore $\sqrt2-1$. One message
suffices for zero error, since Alice can send a fair bit.

\section{Other statistical conventions}\label{sec:variants}

If a public output is required at each leaf, fix the output as
part of the shape and take both local output laws to be the
corresponding point masses. Rescaling preserves this condition.

One may instead compare the corrupted party's simulated view
jointly with \emph{only} the honest output. Now a simulator for
Alice may report a local output $\alpha'$ different from the ideal
$\alpha$. It uses a distribution $s^A_{x\alpha}(t,\alpha')$,
and its projected mass becomes
\[
 \sum_\alpha F_{xy}(\alpha,\beta)s^A_{x\alpha}(t,\alpha').
\]
Compare this with $R_{xy}(t,\alpha',\beta)$. The simulator lifts
its record using $\alpha'$ in the conditional sampling argument.
Bob uses the symmetric rule. The normalization group in the proof
of Theorem~\ref{thm:compression} now sums over the reported output
as well as over $t$ within a branch. Each term inside an absolute
value still scales by the same coefficient, so the dimension
bound and decision proof are unchanged.

\appendix
\section{Formal verification}\label{sec:lean}
The \href{https://github.com/guyz/papers/tree/main/2026/mpc/statistical-rounds}{Lean sources and verification guide}
use Lean~4.36.0 and a pinned version of Mathlib. In the namespace
\texttt{StatisticalRounds}, the theorem \texttt{compression\_iff}
identifies the attainable statistics for countably branching trees
with those for a fixed alphabet of size $k\ge H$. The statistics
include the simulator masses, all the projected errors and all the
real output probabilities. The theorem \texttt{realized\_compact}
proves compactness, \texttt{minimum\_error} gives attainment, and
\texttt{minimum\_on\_closed} with \texttt{correct\_closed} permits
a separate exact output law when feasible. The alphabets are finite,
with nonemptiness as required for the maximum and for choosing
local output distributions.

For independent discrete tapes, \texttt{Discrete.simulation\_iff}
checks projection and reconstruction assuming the local rectangle
property for each transcript and output pair. The scalar results
\texttt{FairBit.tv\_eq}, \texttt{FairBit.lower} and
\texttt{FairBit.attains} verify the minimum for two independent
Bernoulli laws.

\texttt{Encoding.message\_query\_iff} and
\texttt{Encoding.bit\_query\_iff} verify the reductions to finite
existential polynomial formulas for the two separate budgets.
\texttt{Tree.compress\_errors} and \texttt{error\_query\_iff}
give the smaller bound when the output law may change.
\texttt{least\_threshold} proves attainment whenever feasible.
For rational tables \texttt{algebraic\_threshold} additionally
assumes \texttt{UnivariateElimination}, the existence of a finite
rational polynomial sign description for each resulting set of
thresholds. Mathlib supplies the linear algebra, topology of
finite-dimensional spaces, summability and compactness results.

The text supplies the passage from tape protocols to behavioral
trees, the argument for general tapes, the combined budget,
the variants in Section~\ref{sec:variants}, the complexity estimates
and the use of quantifier elimination and root isolation.
\end{document}